\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.18in,right=1.18in,top=1.06in,bottom=1.05in,
            headheight=16pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,booktabs,graphicx,xcolor}
\definecolor{Ink}{HTML}{172F41}
\definecolor{Sea}{HTML}{00675F}
\definecolor{Slate}{HTML}{446173}
\definecolor{Pale}{HTML}{BED0D4}
\usepackage[colorlinks,linkcolor=Sea,urlcolor=Sea,citecolor=Sea,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,unicode=true]{hyperref}
\hypersetup{pdfauthor={Silas Hokanson}}
\makeatletter
\let\journal@bib\thebibliography
\renewcommand{\thebibliography}[1]{%
  \journal@bib{#1}%
  \small\setlength{\itemsep}{3.2pt plus 1pt minus 1pt}%
  \setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3ex \@plus -1ex \@minus -.2ex}{1.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -1ex \@minus -.2ex}{.85ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex \@plus -.5ex}{.65ex}%
  {\normalfont\normalsize\bfseries\color{Ink}\raggedright}}
\def\ps@journal{%
 \def\@oddhead{\vbox{\hbox to \textwidth{\color{Slate}\sffamily\footnotesize
  \ShortTitle\hfil\thepage}\vskip4pt\hbox to \textwidth{\color{Pale}\rule{\textwidth}{.45pt}}}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{paper}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\itshape}{}{\color{Ink}\bfseries}{.}{.5em}{}
\newtheoremstyle{exampletext}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\normalfont}{}{\color{Ink}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{exampletext}

\providecommand{\TypesetTitle}{\PaperTitle}
\newcommand{\PaperFront}{%
 \thispagestyle{empty}
 \noindent{\color{Sea}\rule{.145\linewidth}{2.5pt}}\par
 \vspace{1.25em}
 {\color{Ink}\raggedright\fontsize{23}{26.4}\selectfont\bfseries\noindent\TypesetTitle\par}
 \vspace{.8em}
 \noindent{\color{Slate}\sffamily\small\PaperByline\par}
 \vspace{.25em}
 \noindent{\color{Slate}\sffamily\footnotesize License: CC BY 4.0\par}
 \vspace{1.5em}
 \begingroup
 \setlength{\leftskip}{.04\linewidth}
 \setlength{\rightskip}{.04\linewidth}
 \noindent{\color{Sea}\sffamily\bfseries\small Abstract}\par
 \vspace{.32em}
 \noindent\PaperAbstract\par
 \endgroup
 \vspace{.65em}
 \noindent{\color{Pale}\rule{\linewidth}{.5pt}}\par
 \vspace{.42em}}
\newcommand{\PaperTitle}{Product entropy and saturated factors for affine points and complete flags}
\newcommand{\PaperByline}{Silas Hokanson, with GPT~6.3 Astra, Gemini Neon and Claude}
\newcommand{\ShortTitle}{Product entropy and saturated factors}
\newcommand{\PaperAbstract}{%
An independent, identically distributed sequence of tuples of real linear
and affine maps generates a joint stationary observation of complete
flags and affine points. We assume finite support, joint Zariski density
of the determinant-normalized matrices in the product of special linear
groups, positive determinants, and, in each affine factor, negative
top exponent and no common fixed point. We prove that a strict loss
from the entropy rate of the exact products to the first-letter
information of the observation forces one point, or one flag observed
without its point, to contribute its full Lyapunov capacity conditionally on all
remaining data. Iteration gives a finite minimum formula, also with
observed marks. In particular the dimension of the stationary measure
on the real projective line is determined by random walk entropy and the exponent gap without
a separation hypothesis. The proof combines entropy estimates in
arbitrarily deep refinement intervals with tests based on independent
random suffixes. A high-frequency estimate of Li bounds erroneous
acceptance, and each suffix observation can be used at all scales.}

\hypersetup{pdftitle={\PaperTitle}}
\begin{document}
\pagestyle{journal}
\PaperFront
\section{Entropy of a complete observation}\label{inverse:intro}

How much information about a random product is carried by its attracting
flag and its action on a contracting affine space? The exact product
gives an upper bound, as does the sum of the contraction rates in
local coordinates. There are also intermediate bounds. One can specify
only the linear product and charge the point its full geometric cost.
With several factors one can make this choice separately in each,
even when the letters are strongly dependent across factors. We prove
that these bounds suffice for the joint observation of all the points
and complete flags. The main step is an inverse theorem at the level
of conditional information.

\subsection{The walk and the observations}

All logarithms and entropies are natural. Let $(W_i,U_i)$ be independent
identically distributed pairs, where $W_i$ takes values in a finite
alphabet $\mathcal A$ with positive weights. The mark $U_i$ takes
values in a standard Borel space and may be constant. Write $W^n,U^n$
for prefixes and $U^\infty$ for the mark sequence. Each letter $w$
specifies a tuple of invertible maps indexed by $1\le j\le k$, with
$d_j\ge2$. A linear factor acts by $A_j(w)\in\mathrm{SL}_{d_j}(\mathbb R)$.
An affine factor acts by $x\mapsto A_j(w)x+t_j(w)$, with positive
determinant. Assume the tuples
\[
 \bigl(\bar A_j(w)\bigr)_{j=1}^k,\qquad
 \bar A_j=(\det A_j)^{-1/d_j}A_j ,
\]
generate a Zariski dense subgroup of $\prod_j\mathrm{SL}_{d_j}$.
Products are written in word order, so that the rightmost map acts
first. Write $\lambda_{j,i}$ for the almost sure limits of $1/n$
times the decreasing log singular values of the original linear products.
These exponents are simple. In every affine factor assume
$\lambda_{j,1}<0$ and that the letters have no common fixed point.

Write $F_j$ for the full attracting flag, consisting of nested
subspaces of dimensions $1,\ldots,d_j-1$, and $Y_j$ for the limiting
image of $0$ in each affine factor. They are constructed from the
same future word in Section~\ref{inverse:matrix}. A cut $B$ has
states $B_j=0$ (omit), $1$ (observe $F_j$), or $2$ (observe $F_j,Y_j$),
with $2$ available only in affine factors. Let $X_B$ denote that
observation. Let $G_{n,B}$ record the exact length-$n$ products in
states $1$ and $2$, respectively linear and affine. Set
\[
 b_B=I(W_1;X_B\mid U^\infty),\qquad
 h_B=\lim_{n\to\infty} n^{-1}H(G_{n,B}\mid U^n).
\]
The limit exists by subadditivity. In the absence of marks $b_B$
is the Furstenberg entropy of the joint stationary observation, since
its law given $W_1=w$ is the image of its law under $w$. Define
\[
 \begin{aligned}
 S_j&=\sum_{p<q}(\lambda_{j,p}-\lambda_{j,q}),&
 C_j&=-\sum_i\lambda_{j,i}\quad\text{in affine factors},\\
 K_B&=\sum_{j:B_j\ge1}S_j+\sum_{j:B_j=2}C_j .
 \end{aligned}
\]

\begin{theorem}[Saturation and the minimum formula]\label{inverse:main}
For every cut $B$, $b_B\le h_B$. For $B_j>0$ and the coordinate
vector $e_j$ one has
\[
 b_B-b_{B-e_j}\le K_B-K_{B-e_j}
 =\begin{cases}
 C_j & B_j=2,\\
 S_j & B_j=1 .
 \end{cases}
\]
If $b_B<h_B$, equality holds in this inequality for at least one
$j$. In particular the point contribution at state $2$ is taken
conditionally on its own complete flag and all other retained data.
For every cut $A$,
\begin{equation}\label{inverse:minimum}
 b_A=\min_{B\le A}\bigl\{h_B+K_A-K_B\bigr\}.
\end{equation}
\end{theorem}

\begin{corollary}[The real projective line]\label{inverse:line}
For a single $\mathrm{SL}_2(\mathbb R)$ factor without marks, let
$h$ be the entropy rate of the exact products and $\chi$ the top
exponent. The stationary measure on $\mathbb P^1(\mathbb R)$ is
exact dimensional of dimension $\min\{1,h/(2\chi)\}$. The same
holds for the inverse walk.
\end{corollary}

Exact dimensionality means that the log mass of the ball about a
sampled point divided by the log radius has the asserted limit almost
surely. For a single affine factor the formula for the pair is
\[
 I(W_1;F,Y\mid U^\infty)
 =\min\{h_2,C+h_1,C+S\}.
\]
The hypotheses place no restriction on coincidences or distances
between products of equal length.

\subsection{Context and proof strategy}

Hochman and Solomyak \cite[Theorem~1.1]{inverse:HS} proved the
projective-line formula under a Diophantine separation condition
on distinct products, and exact dimensionality without that condition.
By a formula of Ledrappier the dimension is $\min\{1,h_F/(2\chi)\}$
without such a condition, where $h_F$ is the Furstenberg entropy
\cite[Remark~1.2(3)]{inverse:HS}. What remains is to compute $h_F$.
Rapaport and Ren \cite[Theorem~1.2]{inverse:RR} proved the analogue
of the Hochman--Solomyak formula on the complex projective line under
a weaker Diophantine condition, and noted that the formula is expected
without it. Corollary~\ref{inverse:line} removes the condition on
the real line.

The dimension question is closely tied to absolute continuity above
the threshold $h>2\chi$. Paik and Shmalo \cite{inverse:PS} proved
absolute continuity in that range for finitely supported Zariski dense
laws on $\mathrm{PSL}_2(\mathbb R)$ whose distinct products of equal
length are exponentially separated. Under that hypothesis full
dimension follows from the Hochman--Solomyak formula. In concurrent
work, Kittle and Kogler \cite[Theorem~1.1]{inverse:KKac}, in a draft
posted as work in progress on 19 December 2026, prove absolute
continuity for $h>2\chi$ for finitely supported, strongly irreducible
and proximal laws on $\mathrm{SL}_2(\mathbb R)$, without a separation
hypothesis. The first step of their proof takes dimension one for the
stationary measures of the walk and of its inverse from Theorem~1.1 of
an unpublished manuscript, \emph{Dimension of Furstenberg measures on
the real projective line without separation}, which they cite. As
quoted there, that statement is the case $h>2\chi$ of
Corollary~\ref{inverse:line}. The manuscript is not publicly available
at the time of writing.

For self-similar measures on the line the corresponding
formula was proved recently
\cite[Theorem~1.1]{inverse:KK}, \cite{inverse:OAI}, with extensions
to diagonal self-affine systems \cite{inverse:R} and to self-similar
systems in Euclidean space \cite{inverse:Hu}. Those results concern
other actions and do not contain Corollary~\ref{inverse:line}.

Ledrappier and Lessa \cite[Theorems~1.3 and~1.6]{inverse:LL}
established exact dimensionality for discrete walks on complete flags
under their moment and nondegeneracy hypotheses and related dimension
increments to conditional entropy. For contracting affine systems,
Li, Pan and Zhang \cite[Theorems~1.2 and~1.3]{inverse:LPZ} express
point dimension through Furstenberg entropy under Zariski density
and prove a projection theorem without separation. They note that
their method says nothing directly about the entropy itself
\cite[Section~1.3]{inverse:LPZ}. Our question is
the value of the entropy itself for a complete observation. Formula
\eqref{inverse:minimum} uses the law of exact finite products. It
does not evaluate an arbitrary partial flag or the affine point
observed alone.

Suppose every possible single deletion saves strictly less information
than its capacity. We prove that the exact products then have entropy
rate $b_B$. In coordinates based at an independent transpose flag,
each factor has a unique fastest contracting scalar. Its conditional
dimension is strictly below one. A stopping argument converts this
fact into a strict bound on the number of fine cells needed to capture
positive mass, given the fine labels outside any chosen set of these
scalars and a coarse label. The bound must hold even at depths much
larger than the amount of refinement.

Next we test a candidate product by appending a random word to the
unknown product and observing the resulting stationary output.
Undoing the candidate amplifies a small discrepancy. In an affine
factor this produces a translation of the last point coordinate
before it can move the accompanying flag appreciably. In a linear
factor it produces a translation of a single flag entry. Li's
twisted operator estimate \cite[Theorem~4.19]{inverse:Li} gives a
simultaneous bound on the chance that the resulting translations
enter the short list of cells. This is the one deep external theorem
on which the proof of Theorem~\ref{inverse:main} rests, and we use
it without proof. It enters only in Lemma~\ref{inverse:box}, and
through it in Proposition~\ref{inverse:testsprop}. The other cited
inputs are standard facts on random matrix products, quoted in
Section~\ref{inverse:matrix}, and Chevalley's theorem. The upper
bounds in Theorem~\ref{inverse:main} do not use Li's estimate.

A fixed finite collection of such
observations tests candidates at every sufficiently small scale.
The last step compares its information to the entropy of successive
refinements of the product. Only polynomially many dyadic ranges of
distances occur at length $n$, even when the finest range lies at
arbitrary depth.

We prove the theorem first for finite marks, writing the pair as a
single letter whenever convenient. Conditioning on the mark stream
makes this enlargement immaterial. For a fixed cut we drop omitted
factors, normalize all purely linear products to determinant one
and write $X,G_n,b,h$ for the resulting full observation, product
and rates. Normalization preserves flags and gaps. The vector of
letter counts recovers the scalar multipliers at entropy cost at
most $|\mathcal A|\log(n+1)$, also conditionally. Density passes
to every subproduct. We may therefore work with the top cut, and
assume $k\ge1$.

\section{Matrix estimates and simultaneous fluctuations}\label{inverse:matrix}

We use Euclidean norms, including the induced norms on exterior
powers and the Hilbert--Schmidt norm on traceless matrices.
Write $s_i(A)$ for decreasing singular values. For a word $P$,
$A_P$ denotes its linear matrix in a specified factor and $|P|$
its length. Constants in exponential probability estimates may
depend on the law and on a fixed tolerance. A bound uniform in a
unit vector is a bound for each fixed vector with the same constants.

\subsection{Estimates for a fresh word}

We record the inputs from \cite[Lemmas~2.49 and~2.52, Propositions
2.53--2.56]{inverse:Li}. The normalized group and its subproducts
are split connected semisimple algebraic groups with simply
connected derived group. Finite support gives a finite exponential
moment. Transposition and inversion of the letters preserve the
density hypothesis. The standard representation, each exterior
power of degree $1$ through $d-1$, and the adjoint representation
on $\mathfrak{sl}_d$ of a factor are irreducible and proximal.
In the adjoint case the highest line is spanned by $E_{1d}$, the
matrix unit, and the top singular value is $s_1/s_d$.

The joint full flag has a unique stationary law. In the representations
just listed the corresponding highest lines have a stationary law
assigning mass at most $C r^\alpha$ to the projective $r$-neighborhood
of any hyperplane, for some $\alpha>0$. The normalized singular
logarithms have strictly decreasing drifts per factor and exponentially
small probabilities of deviations larger than $\eta n$, for each
$\eta>0$. The same deviation bound holds for the original matrices
by the bounded independent log determinant sums. For a unit vector
the norm of the product acting on it has log within $\eta n$ of
the top log singular value except with exponentially small
probability. Indeed the projection onto the top right singular
line has modulus at least $e^{-\eta n}$ outside such an exception.
The top left singular line similarly avoids an $e^{-\eta n}$-strip
about any fixed hyperplane. The second singular value divided by
the first is exponentially small with the same type of exception,
by the strict gaps. Thus the image line of a fixed vector is
exponentially close to the top left singular line, by taking
$\eta$ small enough. These statements also hold in the inverse
and transpose walks.

In particular for a fixed prefix $P$ and an independent word $D$
of length $m$,
\begin{equation}\label{inverse:fresh}
 \mathbb P\left(
 \left|\log\frac{s_i(A_{PD})}{s_i(A_P)}-m\lambda_i\right|
 >\eta m\right)\le C_\eta e^{-c_\eta m}.
\end{equation}
For each exterior norm the upper comparison follows by
submultiplicativity. For the lower one, apply the transposed
product to a maximizing left singular vector of the prefix in
that exterior power, then use the vector estimate for the fresh
transpose. Subtract consecutive degrees, using the determinant
at the top degree. Single-letter changes of each log singular
value are bounded by invertibility and finite support.

To realize the attracting flag on the path, start with the
stationary law $\nu$ and take the random measures $(A_{W^n})_*\nu$.
Against a countable dense family of continuous functions these
are bounded martingales. The singular gaps and stationary hyperplane
bounds in every exterior degree concentrate the measures at the
top left singular flags, so their weak limit is a point mass.
Its location $F$ has law $\nu$ and obeys $F=A_{W^n}F\circ T^n$,
where $T$ is the shift. The identical construction applies to
transpose flags. In an affine factor, the negative top exponent
gives a block length $m$ with $\mathbb E\log\|A_{W^m}\|<0$,
by boundedness after division by length and convergence. Hence
$\mathbb E\|A_{W^m}\|^p<1$ for some $0<p<1$. Summing the $p$-moments
of successive block translation terms gives almost sure convergence
to $Y$ and a uniform $p$-moment for $Y$ and every finite prefix
translation. In particular $X=G_n(X\circ T^n)$.

\subsection{The effect of variable determinants}

\begin{lemma}\label{inverse:clt}
The vector of all log singular values of the original length-$n$
products, centered by $n\lambda$ and divided by $\sqrt n$, converges
in law to a centered Gaussian whose support contains
\[
 \bigoplus_j\left\{x\in\mathbb R^{d_j}:\ \sum_i x_i=0\right\}.
\]
The assertion also holds for the transpose walk.
\end{lemma}

\begin{proof}
On the product of full flags use the Iwasawa cocycle of the
normalized linear tuple. Its $i$th component in one factor is
the log norm induced between the corresponding successive
one-dimensional quotients. Append the additive log determinants
of the original matrices. This is a continuous cocycle for the
product of the normalized group with a real vector group acting
trivially in the extra coordinates. The first component is
centerable by \cite[Theorem~4.16(a)]{inverse:BQ} on the connected
semisimple group with Zariski dense walk and finite second moment.
Thus a continuous coboundary corrects it to a cocycle of constant
mean. The determinant coordinates already have constant mean.
The joint flag law is unique and the one-step supremum has finite
second moment, so \cite[Theorem~3.4 and (3.11)]{inverse:BQ}
gives a Gaussian limit with covariance the stationary second
moment of the centered corrected cocycle.

Take linear combinations giving the log volumes along each flag
space for the original products. At independent stationary input
these differ from the corresponding exterior log operator norms
by tight errors, by the stationary hyperplane bounds. Their drifts
are the sums of the first $i$ exponents. Thus we have the joint
central limit theorem for all exterior log norms, and by differences
for singular logarithms. We verify the claimed support to account
for possible correlations with determinants.

Let coefficients $c_{ji}$ in the exterior log norms, including
$i=d_j$, give zero limiting variance. The centered corrected
combination vanishes for each letter on the stationary support,
by continuity and the covariance identity. The support is forward
invariant. For any word $g$ whose matrices in every factor have
real eigenvalues of distinct moduli, the simultaneous attracting
eigenflags belong to the support. Indeed iterate $g$ on a stationary
flag transverse in every degree, using the hyperplane bounds.
Summing the cocycle there cancels the coboundary and yields
\begin{equation}\label{inverse:jordan}
 \sum_{j,i}c_{ji}\log\rho(\wedge^i A_{g,j})=c_* |g|,
\end{equation}
where $\rho$ is spectral radius and $c_*$ is the combined drift.

Such a word exists. Along products with all singular gaps tending
to infinity take simultaneous limits of the exterior operators
divided by their norms. Each limit in degrees $1,\ldots,d_j-1$
is rank one. Right multiply by a single positive word making the
trace of each resulting limit nonzero. Each such requirement is
nonempty Zariski open by irreducibility, insensitive to scalars,
and the normalized product group is irreducible as an algebraic
variety. The positive semigroup is Zariski dense since its closure
is a group. Indeed the closures of the sets of powers starting
at successive positive indices stabilize by Noetherianity and
are translates of one another, so they contain inverse powers.
The perturbed rank-one limits have a simple nonzero eigenvalue.
For large indices all exterior operators therefore have simple
dominant eigenvalues in modulus, giving the required real spectrum.

Fix one such $g$, and use ordered eigenbases for $A_{g,j}$. Let
$\Delta_{ji}(v)$ denote the leading minor of size $i$ of $A_{v,j}$
in these bases. If all these minors are nonzero, apply
\eqref{inverse:jordan} to $g^n v$ and subtract $n$ times the
identity for $g$. This is legitimate for large $n$, since dividing
each exterior product by the signed top eigenvalue of the power
gives a limit with unique nonzero eigenvalue $\Delta_{ji}(v)$.
Consequently
\[
 \sum_{j,i} c_{ji}\log|\Delta_{ji}(v)|=c_*|v|.
\]
Apply this last formula to $v g^{2n}w$ and separately to its
three terms, with $v,w$ having all leading minors nonzero.
For $i<d_j$ let $r_{ji}<1$ be the modulus of the eigenvalue
ratio at positions $i+1,i$ of $A_{g,j}$. Cauchy--Binet gives
\[
 \frac{\Delta_{ji}(v g^{2n}w)}
 {\Delta_{ji}(v)\Delta_{ji}(g^{2n})\Delta_{ji}(w)}
 =1+r_{ji}^{2n}D_{ji}(v,w)+o(r_{ji}^{2n}),
\]
so all required minors are eventually nonzero. Here $D_{ji}$
is the product of two ratios to the leading minors, replacing
column $i$ by $i+1$ in the numerator for $v$, and row $i$ by
$i+1$ for $w$. These are the unique second terms in modulus
for the diagonal power. The determinant ratio is one.

If any $c_{ji}$ with $i<d_j$ is nonzero, divide the subtracted
log identity by the largest corresponding $r_{ji}^{2n}$ and
pass to the limit. It follows that $\sum c_{ji}D_{ji}=0$ over
the maximizing indices. These ratios are scalar invariant. By
density the rational identity holds on the normalized product
group in each argument. Taking $I+E_{i,i+1}$ and $I+E_{i+1,i}$
in just one maximizing factor, and identities elsewhere, isolates
its coefficient, a contradiction. Thus only determinants can
enter a zero-variance combination. This proves the support
claim. Transposition preserves the hypotheses.
\end{proof}

\section{Conditional entropy in triangular coordinates}\label{inverse:scalar}

In Sections~\ref{inverse:scalar} to~\ref{inverse:tests} the marks take
finitely many values. General marks return in the proof of
Theorem~\ref{inverse:main} at the end of Section~\ref{inverse:recovery}.

Take a two-sided sequence of the pairs and a joint transpose
flag $V$ from the independent past. Write $V_n=V\circ T^n$.
Then $V_n=A_{W^n}^{\,t}V$ factor by factor. Choose measurable
orthogonal matrices $O(V)$ with columns adapted to these flags.
For a prefix $P=W^n$ the matrix
\[
 J_P=O(V)^t A_P O(V_n)=L_P D_P
\]
is lower triangular, with $D_P$ diagonal and $L_P$ unit lower
triangular. For any fixed product independent of $V$, the quantities
\begin{equation}\label{inverse:chart}
 \max_i\bigl|\log |(D_P)_{ii}|-\log s_i(A_P)\bigr|,
 \qquad \log\max\{\|L_P\|,\|L_P^{-1}\|\}
\end{equation}
have uniform exponential tails. The leading minors in modulus
are the volumes of the transposed images of the initial wedges
of $O(V)$. Their ratios to the corresponding exterior operator
norms have negative logs with exponential tails by the stationary
strip estimate. Divide consecutive minors for the diagonal.
Replacing the last selected row of a leading minor by a later
row and dividing by that minor gives a lower entry of $L_P$,
and its numerator is bounded by the exterior norm. The inverse
is polynomial in the entries.

In these frames use the following scalar coordinates, with rate $a_x$
for coordinate $x$.
\begin{itemize}
\item The point has coordinates $O(V)^tY$, of rates $-\lambda_i$.
The affine transport has linear part $L_P D_P$.
\item Represent the flag by the unique unit lower triangular
matrix $N$ whose first $i$ columns span the $i$-space in the
frame. The coordinates $N_{ib}$, $i>b$, have rates
$\lambda_b-\lambda_i$. Transport sends $N$ to
$L_P D_P N D_P^{-1}$.
\end{itemize}
The chart exists almost surely. Indeed each leading Pl\"ucker
coordinate is nonzero by the stationary strip bound for a fixed
frame. Each entry below the diagonal is a ratio of a minor with
one row replaced to a leading minor. The point moment and the
same bound show that $\log(2+|x|)$ has a uniform exponential
tail at any fixed frame before conditioning on forward data.
The inverse chart is smooth on the full Euclidean coordinate
space by the column description.

A list is admissible if it takes an initial segment of each point
and of each column below the diagonal. In these chains predecessors
have strictly smaller rates. A list transports bijectively given
the word and the initial frame. Differences are first multiplied
by diagonal factors, with log moduli $-n a_x+o(n)$ almost surely
by \eqref{inverse:chart}, then by an invertible triangular matrix
of subexponential norm and inverse norm. In particular the slope
for a new scalar given its predecessors has bounded one-step log
modulus. Write $Z$ for the whole coordinate list.

We sometimes give an intrinsic part $B$ of $X$ exactly as side
data, consisting of any collection of entire flags or points,
and use lists in the remaining arrays. Here $B$ denotes the
observation itself. Let $\mathcal S=(V,U^\infty,B)$, with $B$
possibly empty. For an admissible list $A$ put
\[
 \beta(A)=I(W_1;A\mid\mathcal S).
\]
We use the same symbol for a list and its random vector of values.
The chain rule gives
\begin{equation}\label{inverse:word}
 I(W^n;A\mid\mathcal S)=n\beta(A).
\end{equation}
Indeed, for $(B,A)$ given $(V,U^\infty)$, undoing the preceding
letters in each summand gives the input observation bijectively,
with the shifted mark sequence and pulled-back frame. Before
conditioning on these data the frame has its stationary law
after averaging the preceding letters, and is independent of
the fresh pairs. This gives the identity for $(B,A)$, and
subtraction gives \eqref{inverse:word}. For the whole intrinsic
observation the frame is unnecessary. Conditional on $U^\infty$,
the word acts through $G_n$ on an independent tail, giving
$nb\le H(G_n\mid U^n)$ and hence $b\le h$.

For $u\ge0$ let $[x]_u$ record the half-open dyadic interval of side
$2^{-\lfloor u/\log 2\rfloor}$ containing $x$. On vectors use
coordinatewise labels, allowing a different depth per coordinate.

\begin{lemma}[One scalar]\label{inverse:scalar-lemma}
If $x$ can be appended to $A$, its conditional law given
$(\mathcal S,A)$ is almost surely exact dimensional of dimension
\[
 \gamma_{x\mid A}
 =\frac{\beta(A,x)-\beta(A)}{a_x}\in[0,1].
\]
The sampled information $-\log\mathbb P([x]_u\mid\mathcal S,A)$,
meaning the negative log probability of the realized label,
divided by $u$ converges to this value in $L^1$.
\end{lemma}

\begin{proof}
We give the scalar argument, related to \cite[Section~7]{inverse:LL},
with the additional conditioning explicit. Put
$C_i=(\mathcal S,A)\circ T^i$, $x_i=x\circ T^i$, and let $\eta_i$
be the conditional law of $x_i$ given $C_i$. The conditional law
$\sigma_i$ of $x_{i-1}$ given $(C_{i-1},W_i)$ is the image of
$\eta_i$ by the known map $z\mapsto s_i z+t_i$ of that fiber.
Indeed the letter recovers the input side data and predecessors
bijectively, with no further restriction on the independent tail
given its mark stream. The extra past determines only the frame.
For the sampled letter let $p_i=\mathbb P(W_i\mid C_{i-1})$.
For open intervals about the sampled point set
\[
 R_i(r)=\frac{\sigma_i(B(x_{i-1},r))}
                   {\eta_{i-1}(B(x_{i-1},r))}.
\]
We have $R_i(r)\le1/p_i$. Conditional on the side and sampled
letter, $\mathbb P(\sup_r R_i(r)^{-1}>M)\le 2/M$.
In fact cover any compact subset of the exceptional set by
finitely many witness intervals and remove redundant intervals.
The remaining multiplicity is at most two, since among three
intervals meeting at a point two cover the third after discarding
any nested ones. Sum the mass inequalities and use inner regularity.
The supremum can be taken over rational radii. Differentiation
of finite measures on the line gives
\[
 \log R_i(r)\longrightarrow
 f_i=\log\frac{d\sigma_i}{d\eta_{i-1}}(x_{i-1})
 \quad(r\downarrow0).
\]
Equivalently this differentiation follows by approximating the
density in $L^1(\eta_{i-1})$ by continuous functions and using
the same interval maximal bound for the absolute error measure.
The logs have an integrable supremum in absolute value, since
$\mathbb E(-\log p_i)\le H(W_1)$, and
$\mathbb E f_i=\beta(A,x)-\beta(A)$.

For $r_{i,n}=|s_i\cdots s_n|$ the exact fiber maps give
\[
 -\log\eta_0(B(x_0,r_{1,n}))
 =-\log\eta_n(B(x_n,1))+\sum_{i=1}^n\log R_i(r_{i,n}).
\]
The first term divided by $n$ tends to zero almost surely by
stationarity, integrability and Borel--Cantelli. Integrability
follows from the finite entropy of a fixed fine grid, by the
coordinate tail. The sum divided by $n$ tends to $\mathbb E f_1$.
Indeed for terms of remaining length at least $m$ the error from
the ergodic average of $f_i$ is bounded by the corresponding
average of shifts of
$\sup_{l\ge m}|\log R_1(r_{1,l})-f_1|$. Its expectation tends
to zero by dominated convergence. The last $m$ terms disappear
by the same integrability argument. Since
$-\log r_{1,n}=n a_x+o(n)$, sandwiching an arbitrary radius
between the radii at indices nearest
$(1\pm\epsilon)\log(1/r)/a_x$ proves exact dimensionality.

A cell is contained in a ball of twice its side, and the ball
of one side is covered by that cell and its two neighbors.
A sampled cell has a neighbor heavier by a factor $e^t$ with
probability at most $2e^{-t}$, by summation conditionally.
Thus the normalized sampled grid information converges in
probability. It is uniformly integrable for $u\ge1$. The unit
label has integrable information, and inside it there are at
most $e^u$ refinements, so their conditional information exceeds
$u+t$ with probability at most $e^{-t}$. This also gives the
upper bound one on the dimension.
\end{proof}

Consequently every deletion in the theorem has the asserted
capacity bound, by inserting the target scalars successively
with all remaining intrinsic data as $B$. We will use repeatedly
the following observation about restriction. For a discrete label
$D$, side data $C$ and event $E$ of probability $p>0$, the
conditional entropy under the restricted law satisfies
\begin{equation}\label{inverse:restriction}
 0\le \mathbb E[-\log\mathbb P(D\mid C)\mid E]
       -H_E(D\mid C)\le\log(1/p).
\end{equation}
The difference is an averaged conditional relative entropy,
bounded by the relative entropy of the entire restriction.
Thus an $L^1$ information limit after division by a diverging
depth holds for entropies on any sequence of restrictions of
probability bounded below.

\section{Strict entropy bounds for refinements}\label{inverse:windows}

\subsection{An upper bound at arbitrary starting depths}

Use any admissible coordinate list $Z'$ in the arrays outside
$B$. Choose starting depths $s_x\ge0$ constant within each array,
and fixed refinement weights $w_x\ge0$ weakly decreasing along
each dependency chain. Write $f_x=s_x+w_x l$ with $l\to\infty$.
We claim, uniformly in starting depths,
\begin{equation}\label{inverse:upper}
 H([Z']_f\mid\mathcal S,[Z']_s)
 \le l\int_0^\infty\!\beta(\{x\in Z':w_x/a_x>t\})\,dt+o(l).
\end{equation}

First drop zero weights, which can only increase the left side
since their coarse and fine labels coincide. If coordinates remain,
put $u=\min_x w_x/a_x$, $n=\lfloor ul\rfloor$. By
\eqref{inverse:word},
\[
 H([Z']_f\mid\mathcal S)
 \le n\beta(Z')+H([Z']_f\mid\mathcal S,W^n).
\]
The last entropy is at most $H([Z']_{f'}\mid\mathcal S)+o(l)$,
where $f'_x=s_x+(w_x-u a_x)l$. To see this, give the input
labels at depths $f'$. Their conditional entropy averages to the
displayed one by the same transport and independence as in
\eqref{inverse:word}. After diagonal transport the input widths
are at most $e^{-f_x+o(l)}$ in probability. Mixing by the remaining
triangular matrix preserves this estimate since earlier coordinates
in the chain have at least the target depth. Thus the additional
log number of possible output labels is $o(l)$ in probability,
and deterministically $O(l)$ by the bounded one-step matrices
and inverses, independently of $s$. This proves the mean estimate.
Subtract the coarse entropy on both sides, using nested grids.
The new weights still obey the order and at least one is zero.
Repeating the operation gives exactly the integral in
\eqref{inverse:upper}. In particular if all weights equal one
its coefficient is the sum of the scalar dimensions along a
list ordered by increasing rates, by telescoping.

\subsection{A loss in the fastest coordinate}

In the rest of the proof of the inverse implication assume that
every available single deletion has a strict deficit. Write $B_j^*$
for the greatest rate in factor $j$. Its unique coordinate $x_j$
and rate are
\[
 \begin{array}{c|c|c}
 &x_j&B_j^*\\ \hline
 \text{affine}& (O(V)^tY_j)_{d_j}&-\lambda_{j,d_j}\\
 \text{linear}& N_{d_j1}&\lambda_{j,1}-\lambda_{j,d_j}.
 \end{array}
\]
Uniqueness uses $\lambda_{j,1}<0$ in an affine factor.
Let $\gamma_j$ be the dimension of $x_j$ given $V,U^\infty$
and all remaining coordinates.

\begin{lemma}\label{inverse:deficit}
Under the strict deficits, $\gamma_j<1$ in every factor.
\end{lemma}

\begin{proof}
Fix $j$. Take as side data $B$ the intrinsic part left after
deleting the target, which is the point in an affine factor or
the flag in a linear one. Write $q$ for the target dimension
$d$ or $d(d-1)/2$ and denote its coordinate vector at frame $V$
by $z$. By \eqref{inverse:upper} the refinement of $z$ from depth
$u$ to $2u$ given $\mathcal S$ has entropy at most
$(q-\eta)u+o(u)$ for some $\eta>0$. Indeed the scalar dimensions
in rate order are at most one and their rate-weighted sum is the
strictly deficient contribution of this target.

Suppose $\gamma_j=1$. Take $q$ independent copies $V^1,\ldots,V^q$
of the joint frame, independent of the entire future. In each
frame the quotient discarding the last coordinate means the list
of all target coordinates except $x_j$. Given this quotient the
fiber is a smooth curve, parametrized by $x_j$. We claim their
tangents at the sampled target form a basis almost surely. For a
point the directions are $O(V^i)e_d$ in the relevant factor.
Their lines, annihilating the transpose hyperplanes, have the
stationary law of the inverse walk, so miss each fixed hyperplane
almost surely. For a flag the fiber is the orbit of the one-parameter
subgroup generated by
\[
 O(V^i)E_{d1}O(V^i)^t.
\]
Indeed left multiplication by $I+t E_{d1}$ changes only that
coordinate in the unit lower matrix. The generator line is the
rank-one map with image the annihilator of the transpose
hyperplane and kernel the annihilator of the transpose first
line. Its law is stationary in the adjoint representation of
the inverse walk, by taking annihilators of the transpose
stationarity identity. It therefore misses every proper linear
subspace. Evaluation from $\mathfrak{sl}_d$ onto the tangent
space at a fixed flag is surjective, as is seen from the
lower triangular directions in an adapted basis. Conditional
on the target, independence of the frames now proves the claim
by successive avoidance of the preceding span.

Use the chart at $V^1$ as reference, writing $z$ in it. Restrict
to a compact good set of probability $p$ arbitrarily close to
one. Here we regard the orthogonal bases themselves as parameters.
Require all coordinate sizes, chart transition derivatives through
order two on fixed neighborhoods and the inverse tangent matrix
norm to be bounded. Such sets exhaust full mass by smoothness
where the charts and tangent basis exist. In every occupied
coarse cell at depth $u$ choose a reference position, for example
its Euclidean center in this chart. For sufficiently large $u$
the tangent matrix there is still uniformly invertible on the
restriction. Express the displacement from that center in this
basis and let $D_1,\ldots,D_q$ record its scalar labels at
depth $2u$. Given the frames and coarse cell these labels and
$[z]_{2u}$ determine one another up to bounded ambiguity.

Write $Q_i$ for the exact quotient in frame $V^i$ and let $C$
collect the frames, $B,U^\infty$ and $[z]_u$. Given $(C,Q_i)$
the labels $(D_r)_{r\ne i}$ have bounded ambiguity. In fact two
positions with the same quotient in the coarse cell differ by
$O(e^{-u})$ in the fiber parameter. Taylor expansion of the
transition to the reference chart gives their difference as
the $i$th tangent at the cell center times that parameter
difference, up to $O(e^{-2u})$. All bounds may depend on the
fixed restriction. Also, given $Q_i$, the coarse $z$ label and
the coarse fiber parameter label determine each other up to
bounded ambiguity, and likewise for fine labels. This follows
from the bounded first derivatives in both directions at these
scales.

Lemma~\ref{inverse:scalar-lemma} applies with frame $V^i$ and
the other frames add independent information only. By
\eqref{inverse:restriction} at depths $2u$ and $u$ the restricted
conditional entropy increment in that scalar is $u+o(u)$.
Consequently
\[
 \begin{aligned}
 H_{\rm good}(D_i\mid C,(D_r)_{r\ne i})
 &\ge H_{\rm good}([z]_{2u}\mid C,Q_i)-O(1)\\
 &\ge u-o(u).
 \end{aligned}
\]
The chain rule gives at least $qu-o(u)$ for the restricted
refinement. Removing the restriction and extra frames gives
at least $pqu-o(u)$ for the original entropy, contradicting
the upper bound for $p$ close enough to one.
\end{proof}

\subsection{Simultaneous stopping at large depths}

Set $c=\min_j B_j^*>0$, $w_j=B_j^*/c$, and give every coordinate
of factor $j$ weight $w_x=w_j$. Henceforth $B$ is empty,
$\mathcal S=(V,U^\infty)$ and $Z$ contains the entire observation.
We use common depths $m$ and $m+l$, meaning
$s_x=w_xm$ and $f_x=w_x(m+l)$. Both $m$ and $l$ tend to infinity,
without any comparison between them. For $\varnothing\ne D\subseteq
\{1,\ldots,k\}$ write
\[
 Q_D=Z\setminus\{x_j:j\in D\},\qquad W_D=\sum_{j\in D}w_j.
\]

\begin{proposition}\label{inverse:strict}
There are constants $\rho_D<W_D$ such that
\begin{equation}\label{inverse:short}
 H([Z]_f\mid\mathcal S,[Z]_s,[Q_D]_f)
 \le \rho_D l+o(l)
\end{equation}
uniformly as $m,l\to\infty$.
\end{proposition}

\begin{proof}
For each $x$ use a clock $K_x(n)$ of drift $a_x$, given by
$-\log s_i(A_{W^n})$ for a point entry and
$\log(s_b/s_i)(A_{W^n})$ for a flag entry $(i,b)$.
Let $\tau_x$ be its first crossing of $s_x$, with bounded
overshoot. By \eqref{inverse:fresh} and the strong law,
$\tau_x/m\to w_x/a_x$ almost surely. The same estimate, summed
over lags from the stopping time, shows
\begin{equation}\label{inverse:drop}
 \mathbb P\{\inf_{n\ge\tau_x} K_x(n)<s_x-R\}
 \le C e^{-c' R}\qquad(R\ge1).
\end{equation}
Indeed a drop of $R$ requires at least a constant times $R$
steps and a fixed proportional deviation from the positive drift.

We first control the frame law at a crossing. For any measurable
set $E$ of flags,
\begin{equation}\label{inverse:stop}
 \mathbb P\{V_{\tau_x}\in E\}
 \le C\,\mathbb P\{V\in E\}^{1/2}.
\end{equation}
Sum over possible lengths $n$ and relax the first crossing to
membership in the bounded overshoot interval. Reverse the order
of the transposed letters at each fixed $n$. Singular values
are unchanged by transpose, and the image of an independent
stationary transpose flag has the conditional law of the
transpose endpoint given these first $n$ letters. Thus the
sum is at most $\mathbb E[N\mathbf1_{\{V_\infty\in E\}}]$ for
one transpose stream, its endpoint $V_\infty$ and the total
number $N$ of visits of the corresponding clock to this interval.
After a visit the conditional probability of a visit at lag $r$
is at most $C e^{-c' r}$ by \eqref{inverse:fresh} for the
transpose walk, increasing $C$ for bounded lags. Summing from
the first visit bounds $\mathbb E N$ uniformly. Summing over
ordered pairs from each visit then bounds $\mathbb E N^2$.
Cauchy--Schwarz proves \eqref{inverse:stop}.

Partition the sample by the order of the crossings, breaking
ties deterministically. Along any sequence of $m,l$ pass to a
subsequence on which the probabilities of all orders converge.
On each part with positive limiting probability consider the
\emph{reverse} crossing order. The ratios $w_x/a_x$ are then
nonincreasing in this order, by their almost sure limits.
It is admissible since predecessors have strictly larger ratios.
For a scalar $x$ with earlier list $A$ in this order we claim
that on the part
\begin{equation}\label{inverse:lower}
 H_{\rm part}([x]_f\mid\mathcal S,[Z]_s,[A]_f)
 \ge w_x l\,\gamma_{x\mid A}-o(l).
\end{equation}

Give the exact earlier coordinates and the prefix stopped at
$\tau_x$. Before restricting, the fresh pairs after this prefix
are independent with the ordinary law. Conditional on the
prefix, $V$, the marks and the exact earlier outputs, the input
scalar has its ordinary disintegration at the pulled-back frame,
tail marks and earlier input values. This follows by inverting
the earlier list. At the input depth $w_xl$ its sampled conditional
information divided by $l$ converges in $L^1$ to
$w_x\gamma_{x\mid A}$. Indeed \eqref{inverse:stop} transfers
convergence in probability from Lemma~\ref{inverse:scalar-lemma}
also for events involving the independent tail, by integrating
over that tail. Uniform integrability follows as in that lemma.
For clarity, the unit label under the stopped law has a uniform
power tail in its absolute index by the fixed-frame coordinate
bound. Its conditional information has a uniform exponential
tail, since among $|i|\le e^{t/2}$ the total conditional mass
of labels of probability below $e^{-t}$ is $O(e^{-t/2})$.
Thus the information estimate survives restrictions of probability
bounded below by \eqref{inverse:restriction}.

On a further event of probability tending to one, the following
bounds hold on the part. The logs in \eqref{inverse:chart}
at the stop and the positive logs of all input coordinate sizes
are $O(\sqrt l)$ by independence of the original frame from
the stopping word and the fixed-frame tails. By \eqref{inverse:drop}
all coordinates outside $A$ have clocks at least $s_y-\sqrt l$
at this time, since they have already crossed. Consequently,
with the prefix and earlier exact coordinates given, all coarse
labels have at most $e^{O(\sqrt l)}$ possibilities. Indeed the
unknown input terms after diagonal scaling have sizes at most
$e^{-s_y+O(\sqrt l)}$ and subsequent triangular mixing is within
the same array. The slope of $x$ has modulus
$e^{-s_x+O(\sqrt l)}$ by bounded overshoot. Its fine output label
therefore determines its input label at depth $w_xl$ up to
$e^{O(\sqrt l)}$ choices. Write $x'$ for the input scalar, set
$C=(\mathcal S,W^{\tau_x},A)$ and denote restriction to the
intersection of the part and the further event by a subscript
$\mathrm{good}$. The chain rule and the last ambiguity bound give
\[
 \begin{aligned}
 H_{\rm good}([x]_f\mid C,[Z]_s)
 &\ge H_{\rm good}([x']_{w_xl}\mid C)\\
 &\quad-H_{\rm good}([Z]_s\mid C)-O(\sqrt l).
 \end{aligned}
\]
The coarse entropy here is $O(\sqrt l)$. The first term on the
right is $w_xl\gamma_{x\mid A}+o(l)$ by \eqref{inverse:restriction}
applied to the unrestricted stopped experiment. This step does
not require independence of the future after revealing the order.
On the part, disclose the further event, keep this lower bound
on the intersection and use nonnegativity on its complement.
The intersection has conditional probability tending to one,
which proves \eqref{inverse:lower}.

For each order under consideration the sum of the lower
coefficients is
\[
 \sum_x\frac{w_x}{a_x}\bigl(\beta(A_x,x)-\beta(A_x)\bigr)
 =\int_0^\infty \!\beta(\{x:w_x/a_x>t\})\,dt ,
\]
where $A_x$ denotes the preceding list. This identity follows
by grouping equal ratios. The right side is the upper coefficient
in \eqref{inverse:upper}. The finite order partition costs
bounded entropy, and all refinements cost $O(l)$ given the
coarse labels. Thus \eqref{inverse:lower} is an equality up to
$o(l)$ term by term on each positive limiting part. Otherwise
the weighted sum would exceed the upper bound.

Fix $j\in D$. With probability bounded below uniformly for
large $m$, $x_j$ crosses first among \emph{all} coordinates.
At time $n$ nearest $m/c$, require its clock above target
by $\epsilon\sqrt n$ and the other fastest clocks below their
targets by $\epsilon\sqrt n$. Lemma~\ref{inverse:clt} gives
positive limiting lower probability. Each fastest clock is a
nonzero functional on its own traceless summand, so these strict
inequalities contain a relative open set of Gaussian support,
allowing for rounding. All slower clocks are below their targets
by order $n$ with high probability. Equation~\eqref{inverse:drop}
excludes earlier crossings of competing clocks up to an event
of vanishing probability.

On each such order $x_j$ is last in reverse order. In the entropy
on the left of \eqref{inverse:short}, give the other missing
labels first at cost at most $\sum_{i\in D\setminus\{j\}}w_i l+O(1)$.
The last term costs $w_j\gamma_j l+o(l)$ by the termwise
equality. All remaining orders cost at most $W_D l+O(1)$.
Lemma~\ref{inverse:deficit} gives a strict saving bounded below
as a proportion of $l$, independently of the subsequence. This
proves the uniform assertion.
\end{proof}

\section{Amplification and concentration of matrix coefficients}
\label{inverse:amplification}

We prepare two estimates for a test of a proposed product. The
first describes an affine discrepancy after a random change of
coordinates. The second bounds simultaneous coincidences in real
intervals by using only one weight per factor in the twisted
operator.

\subsection{Growth of an affine field}

In one affine factor write $w(x)=U x+v$ and use the norm
$\max(\|U\|,|v|)$. For a word $P$ acting affinely define
\[
 T_Pw(x)=A_P^{-1}w(Px),\qquad T_{PQ}=T_Q T_P .
\]
Put $a_i=-\lambda_i$ in this subsection.

\begin{lemma}\label{inverse:field}
For every $\eta>0$, uniformly for unit affine fields and a fresh
word of length $n$,
\[
 \mathbb P\bigl\{|\log\|T_P w\|-a_d n|>\eta n\bigr\}
 \le C_\eta e^{-c_\eta n}.
\]
The linear part is at most $e^{(a_d-a_1+\eta)n}$ with the same
type of exceptional probability.
\end{lemma}

\begin{proof}
First the complex Zariski closure of the affine group generated
by the letters is the full affine group. Here normalized real
density implies complex density, since a polynomial vanishing
on the normalized group vanishes on the real special linear
group by taking real and imaginary parts, hence on the complex
group by products of elementary matrices. In the linear closure
the commutators of the original group coincide with those of
its normalization. Density thus puts all commutators in
$\mathrm{SL}_d(\mathbb C)$ in the closure, generating that
group by elementary matrices. The determinant image is infinite
by negative drift. Consequently the linear closure is
$\mathrm{GL}_d(\mathbb C)$, since it contains a dense union of
determinant fibers. The projection of the affine closure onto
this group is surjective. Indeed its image is a dense
constructible subgroup by Chevalley's theorem
\cite[Tag~054K]{inverse:Chevalley} for the projection of
finite-type complex varieties. It therefore contains a nonempty
open set, meeting each of its translates in the irreducible
group. The translation kernel is invariant under all linear maps,
so it is zero or the whole space. If zero, the unique lift of
$2I$ commutes with every letter and its unique fixed point,
on taking real parts, gives a common fixed point. This proves
the assertion.

Let $(Y,L)$ be the stationary point and the hyperplane of its
joint flag, and take a unit Pl\"ucker vector $e_L$. The line of
\[
 (Y,1)\otimes e_L\ \in\
 \mathbb R^{d+1}\otimes\wedge^{d-1}\mathbb R^d
\]
assigns zero mass to every proper subspace. Indeed its law is
stationary under the tensor of the homogeneous and exterior
actions. Otherwise choose a least dimension of positive-mass
proper subspace. Distinct such spaces have null intersection, so
the maximal mass at that dimension is attained and there are
only finitely many maximizers. Stationarity implies that each
inverse letter permutes them. Their complexifications are then
permuted by the Zariski closure and fixed individually by its
connectedness. Yet the orbit of any displayed tensor spans
the whole complex space. Translations give all first-factor
vectors with the same wedge by linear combinations, and linear
maps give spanning wedges. This contradiction proves the claim.

It follows by compactness that
\[
 \sup_{\|w\|=1}\mathbb P\{|\det(e_L,w(Y))|\le r\}
 \longrightarrow0\quad(r\downarrow0).
\]
The determinant denotes exterior multiplication into the top
degree. For a nonzero field it is a nonzero functional on the
tensor space. For a converging subsequence of fields the evaluations
converge pointwise, which gives uniformity.

Use an independent stationary input $(Z_0,L_0)$, so that
$(P Z_0,A_P L_0)$ has the same law. Pulling the determinant
through the linear part gives
\[
 \begin{aligned}
 (1+|Z_0|)\|T_Pw\|
 &\ge \frac{\|\wedge^{d-1}A_P e_{L_0}\|}{|\det A_P|}
       |\det(e_{A_P L_0},w(P Z_0))|.
 \end{aligned}
\]
The log of the ratio divided by $n$ converges in probability to
$a_d$ by the exterior estimates. The preceding avoidance bound
and tightness of $Z_0$ give the uniform lower limit. The upper
one follows from
$\|A_P^{-1}\|(1+\|A_P\|+|P0|)$ and the point moment.
Thus $n^{-1}\log\|T_Pw\|$ converges in probability uniformly
over unit fields, and in mean by bounded one-step norms and
inverse norms of $T$. Choose a fixed block length so the mean
per step is within $\eta/3$ uniformly. Iterate on the normalized
current field. Subtracting the conditional block means leaves
bounded martingale differences, so the bounded-difference
exponential inequality gives the claimed estimate, absorbing
a final bounded remainder. The linear part is $A_P^{-1}U A_P$,
which gives its bound by singular deviations.
\end{proof}

\subsection{A simultaneous interval bound}

For $j\in D$ let $\mathcal R_j$ be the standard representation
in an affine factor and the adjoint in a linear factor. They
act on vectors and traceless matrices, respectively. We keep the
actual matrices in the following estimate, so standard actions
include determinant multipliers.

\begin{lemma}\label{inverse:box}
Fix a nonempty $D$, $C_*>0$ and $C_b\ge1$. Let $t,N\ge1$.
For a fresh word $M$ of length $m_2=\lceil K_2 L\rceil$,
consider the real variables
\[
 Z_j^* = b_j e^{-B_j^*m_2}
 \langle p_j,\mathcal R_j(A_{M,j}^{-1})v_j\rangle ,
 \qquad j\in D ,
\]
where $p_j,v_j$ are fixed unit vectors and
$e^{-(t w_j+C_*)L}\le b_j\le e^{C_* L}$.
For $K_2$ sufficiently large after $N,t,C_*,C_b$, and a family
of $J$ boxes of side lengths at most $C_b e^{-N w_j L}$,
\[
 \mathbb P\{(Z_j^*)_{j\in D}\text{ belongs to their union}\}
 \le C e^{-\delta L}
      +J\exp\{-N W_D L+C_1(t+1)L\}
\]
for all sufficiently large $L$. The parameters $N,t,C_*,C_b,K_2$
are fixed as $L\to\infty$. The exponent $\delta>0$ may depend on
these choices. The constant $C_1$ is independent of
$N,t,K_2$, and all estimates are uniform in the vectors and the
boxes.
\end{lemma}

\begin{proof}
Write the normalized inverse product as $D_2 D_1$, where $D_i$
are independent blocks of lengths $n_i$ differing by at most one.
Use the joint law on the active subproduct. Let $\bar B_j$ be
the top exponent of $\mathcal R_j$ for this normalized inverse
law. Each actual action equals the normalized action times a
positive multiplier $a_j(M)$, which is one in the adjoint case
and $(\det A_{M,j})^{-1/d_j}$ otherwise. In particular
\[
 \big|\log a_j(M)-(B_j^*-\bar B_j)m_2\big|\le L
\]
except with exponentially small probability in $L$. Here and
below we take deviations of absolute log size $L$ by using a
fixed tolerance for each fixed choice of $K_2$.

In each representation $u_j=\mathcal R_j(D_{1,j})v_j$ has
$\log\|u_j\|=\bar B_j n_1+O(L)$ outside an exponentially small
exception. Its line is exponentially close in $n_1$ to a
highest line by the singular gap and vector estimates of
Section~\ref{inverse:matrix}. Indeed the top left singular
line lies on that orbit by singular value decomposition. For
the adjoint representation it is a conjugate of $E_{1d}$ by
an orthogonal matrix. Choose a joint flag $F_0$ from $D_1$
and the fixed inputs giving those highest lines, and representatives
with signs closest to $u_j/\|u_j\|$. The operator norm upper
bound for $D_2$ is $e^{\bar B_j n_2+O(L)}$ in each representation.
Thus the replacement of the unit directions in $Z_j^*$ has
error bounded by $e^{-c_0 n_1+O(L)}$ for some $c_0>0$
independent of $K_2$, and hence at most $e^{-N w_j L}$ for
large enough $K_2$. All the exceptional probabilities so far
are independent of the target boxes.

For the remaining calculation expose $D_1$ (or its word).
The possible multiplier vectors are indexed by the letter counts
in $M$, at most $(m_2+1)^{|\mathcal A|}$ possibilities. For
each typical vector insert those fixed multipliers and drop the
count restriction on the second block. This union bound keeps
the ordinary random walk law for $D_2$.

Let $\omega_j$ be the highest weight on its own factor, equal
to the first diagonal coordinate in the standard case and
the first minus the last in the adjoint case. Write $\sigma$
for the Iwasawa cocycle. For a unit highest vector at $F$, denoted
by $v_j^{\rm hi}(F)$ up to sign, the log norm under $g$ is
$\omega_j(\sigma(g,F))$. This follows from the quotient line
description, using the first line tensored with the annihilator
of the last hyperplane in the adjoint case. After replacement
the absolute values of the variables are
\[
 \begin{aligned}
 \kappa_j e^{z_j} f_j(D_2 F_0),\qquad
 &z_j=\omega_j(\sigma(D_2,F_0))-\bar B_j n_2,\\
 f_j(F)&=|\langle p_j,v_j^{\rm hi}(F)\rangle|,\\
 \kappa_j&=b_j e^{-B_j^*m_2}a_j(M)\|u_j\|e^{\bar B_j n_2}.
 \end{aligned}
\]
In this expression $a_j(M)$ stands for the fixed typical value.
The $\kappa_j$ lie between $e^{-t w_j L-O(L)}$ and $e^{O(L)}$.
We may restrict to $|z_j|\le C L$ and
$f_j(D_2 F_0)\ge e^{-L}$. Failure has exponentially small
probability uniformly by the vector estimates, approximation
to the left singular line, and its strip bound for $D_2$.
These cutoffs are independent of both the targets and the
chosen histogram. All constants multiplying $L$ in the log
errors are independent of $N,t,K_2$.

For a single enlarged target box take absolute values, splitting
into a bounded number of boxes if necessary. On the cutoffs
majorize its indicator by a nonnegative smooth function
$\Psi(z,F)$. Concretely take the product of fixed smooth interval
bumps in $\kappa_j e^{z_j} f_j(F)$, scaled to widths
$O(e^{-N w_j L})$ and equal to one on the desired intervals.
Multiply by smooth cutoffs in $z_j$ and $f_j^2$, equal to one
on the restrictions and supported on $|z_j|\le C L+1$ and
$f_j\ge e^{-L}/2$. The functions $f_j^2$ are smooth with
uniformly bounded derivatives of every fixed order on the
compact flag variety, and the square roots are smooth on this
support. For the Fourier transform in the $z$ variables,
\[
 \begin{aligned}
 \|\widehat\Psi(\zeta,\cdot)\|_\infty
 &\le C \exp\{-N W_D L+O((t+1)L)\},\\
 \|\widehat\Psi(\zeta,\cdot)\|_{C^\gamma}
 &\le e^{C_{N,t,a}L}(1+|\zeta|)^{-a}
 \end{aligned}
\]
for any fixed positive integer $a$ and $0<\gamma<1$. Indeed
the derivative in $z_j$ of the scalar being tested is at least
$e^{-t w_jL-O(L)}$ on the support, giving the first bound by
volume. Derivatives of fixed orders in $z$ and one derivative
in $F$ cost at most $e^{C_{N,t,a}L}$, including the support
volume. Integration by parts gives the second bound. Both are
uniform in target locations.

For clarity, \cite[Theorem~4.19 and Remark~4.20]{inverse:Li}
on the full flag variety of the active subproduct gives, for
some small $\gamma>0$, $\theta_0<\infty$, $0<\varrho<1$,
\[
 \sup_F\left|\mathbb E\left[
   e^{i\theta(\sigma(D_2,F))}\phi(D_2 F)\right]\right|
 \le C|\theta|^{2\gamma}\varrho^{n_2}\|\phi\|_{C^\gamma},
 \qquad |\theta|\ge\theta_0.
\]
The normalized inverse law on this split semisimple group is
Zariski dense with finite exponential moment. The estimate
applies to all high frequencies. In Fourier inversion use
$\theta=\sum_{j\in D}\zeta_j\omega_j$, with
$|\theta|\asymp|\zeta|$ since the weights belong to distinct
factors. Centering contributes only a phase. On the fixed
low-frequency ball use the first transform bound. On its
complement the integral is
$O(e^{C_{N,t,a}L}\varrho^{n_2})$, taking $a>|D|+2\gamma$.
This is at most $e^{-N W_D L}$ after increasing $K_2$.
Sum over boxes and typical histograms, absorbing the polynomial
factor into the linear error in the exponent. All discarded
events were charged once outside the box sum. This proves the
lemma.
\end{proof}

\section{A common family of observations for all small scales}
\label{inverse:tests}

In a neighborhood of the identity use the affine field $h-I$
in an affine factor and the real matrix logarithm $\log h$ in
a linear factor. Denote these coordinates by $\xi_j(h)$.
The logarithm is traceless there since the determinant equals
one. Define the relative size
\[
 d_0(g_*,g)=\max_j\|\xi_j(g_{*,j}^{-1}g_j)\|^{1/w_j}.
\]
Here and below statements about this size apply when the
relative products are in the indicated neighborhoods.

\begin{proposition}[Tests]\label{inverse:testsprop}
Fix $C_p\ge1$. Under the strict deletion deficits there are
constants $T_0,A_0>2$, $p_0,\delta>0$ with the following property
for large $L$. Given an unknown product $g$, a fixed finite number
of conditionally independent observations are made. Each reveals
a fresh word of length $O(L)$, a fresh independent transpose
flag, and the action of $g$ followed on its right by that word
on a stationary input, together with the marks of the input.
For every $g_*$ and $0<r\le e^{-T_0L}$ there is a test on this
same family with acceptance probability
\[
 \begin{cases}
 \ge p_0,&d_0(g_*,g)\le r e^{-A_0L},\\
 \le e^{-\delta L},&
 r e^{-2L}/C_p\le d_0(g_*,g)\le C_p r .
 \end{cases}
\]
The laws of the observations given $g$ are independent of
$g_*$ and $r$.
\end{proposition}

\begin{proof}
Write the discrepancy in each factor as
\[
 \xi_j(g_{*,j}^{-1}g_j)=r^{w_j}\beta_j \mathcal U_j,\qquad
 \beta_j\ge0,\quad\|\mathcal U_j\|=1 ,
\]
with arbitrary unit choice when $\beta_j=0$. Here $\mathcal U_j$
is a field or a matrix. We first describe
one observation for a nonempty $D$ and numbers $t,t'$.
For the small acceptance bound it will be used when
\begin{equation}\label{inverse:stage}
 \begin{cases}
 e^{-tL}\le\beta_j^{1/w_j}\le C_p & (j\in D),\\
 \beta_j^{1/w_j}\le e^{-t'L} & (j\notin D).
 \end{cases}
\end{equation}
Fix $t\ge3$. The parameters $N,K_1,K_3,K_2$ will be large
in that order, and $t'$ can be chosen arbitrarily large after
them. Constants in expressions $O(L)$ in log errors below are
uniform in these parameters and $t$, since block estimates will
always use absolute log errors bounded by $L$ or fixed multiples
of $L$.

\subsection*{The observation and the list}
Take independent blocks $P,M,E$ of lengths
$m_i=\lceil K_i L\rceil$, $i=1,2,3$, respectively. Put
$H=PME$, $m_H=m_1+m_2+m_3$. Draw $V'$ of the stationary
transpose law and $(X',U'^\infty)$ of the joint stationary input
and mark law, all independently of the blocks and of each other.
The observation is
\[
 (P,M,E,V',g H X',U'^\infty).
\]
Use the frame $V=A_E^t V'$ to read the input. It has stationary
law and is independent of the input. For a common mesh $a<1$,
use dyadic depths $w_j\log(1/a)$ in factor $j$. Let
\[
 R=r e^{c m_H},\qquad s=R e^{C_0L},\qquad
 \varepsilon=R e^{-NL},
\]
where $C_0$ is a large fixed constant and $T_0$ is chosen after
all lengths so $s$ tends uniformly to zero. For each full fine
cell $F$ at mesh $\varepsilon$, let $\pi(F)$ be its pair of
labels, the full coarse label at mesh $s$ and the fine $Q_D$
label at mesh $\varepsilon$. These projections are well defined
by dyadic nesting. Let $p(F)$ be the mass of $F$ under a regular
conditional law of the input coordinates given $V,U'^\infty$.
For every pair of labels $b'$ put
\[
 p_{b'}=\sum_{F:\,\pi(F)=b'}p(F).
\]
Use the empty list when $p_{b'}=0$. Otherwise retain precisely
the cells satisfying
\[
 \pi(F)=b',\qquad
 p(F)/p_{b'}\ge \exp\{-\alpha_D(N+C_0)L\},
 \qquad \rho_D<\alpha_D<W_D .
\]
These lists are measurable by countability. At the sampled pair
the ratios are conditional probabilities given both projections,
the frame and the input marks. Each list has at most
$e^{\alpha_D(N+C_0)L}$ cells. By Proposition~\ref{inverse:strict}
and Markov's inequality applied to sampled information the true
input is in the retained cells with probability at least
$1-\rho_D/\alpha_D-o(1)$ uniformly~in~$r$.

Apply $H^{-1}g_*^{-1}$ to the observed output and read this
candidate input at $V$. The test accepts if its coordinates
are within $\varepsilon^{w_j}$ in each component of factor $j$
of some retained cell, allowing all conditioning labels in
the search. Reject undefined charts. We show that only boundedly
many conditioning labels will matter for a discrepancy as in
\eqref{inverse:stage}.

\subsection*{The displacement after inversion}
Work first with $\max_j\beta_j^{1/w_j}\le C_p$. At cost
$O(e^{-\delta' L})$ in probability for some $\delta'>0$, we
may impose all the following estimates for each fixed discrepancy.
Use the singular, vector and field estimates for each block
with log tolerance $L$, and \eqref{inverse:chart} for $E$ with
output frame $V'$. Bound input point sizes, the point sizes
after $ME$ and the chart coordinates of input flags by $e^{O(L)}$,
using the moment, stationarity and independent-frame strip
bounds. By the rational coordinate formulas, a matrix perturbation
near the identity of size at most $e^{-C L}$ changes the input
flag coordinates by at most $e^{C L}$ times its size for a fixed
sufficiently large $C$. Indeed one can start with the unit lower
representative of size $e^{O(L)}$ whose leading minors are one,
apply the near-identity matrix and use the minor ratios with
denominators still at least $1/2$. The same Lipschitz bound
compares any two matrices in this neighborhood. The choice of
$T_0$ will place all resulting perturbations there.

In an affine factor suppress $j$ and write
$T_P \mathcal U_j(x)=u+U x$. By Lemma~\ref{inverse:field},
\[
 |u|=e^{B_j^*m_1+O(L)},\qquad
 \|U\|\le e^{(B_j^*-a_1)m_1+O(L)},\qquad a_1=-\lambda_1.
\]
Here $K_1$ is large enough for the constant part to dominate.
The exact point displacement at $Y'$ is
\[
 r^{w_j}\beta_j A_E^{-1}A_M^{-1}(u+U(ME Y')) .
\]
The term involving $U$ is bounded by
$R^{w_j}\beta_j e^{-a_1m_1+O(L)}$.
The flag displacement in matrix coordinates has size at most
$R^{w_j}\beta_j e^{-a_1m_H+O(L)}$, by bounding the conjugate
linear part by $\|A_H^{-1}\|\|A_H\|$ times the original norm.
In the input frame the matrix of $A_E^{-1}$ from the frame
$V'$ is $D_E^{-1}L_E^{-1}$. Its last row has norm
$e^{B_j^*m_3+O(L)}$ by the diagonal term and
\eqref{inverse:chart}. All other rows are smaller than
$e^{(B_j^*-g_j)m_3+O(L)}$ with $g_j=\lambda_{d-1}-\lambda_d>0$.
Denote the last row, acting in ordinary coordinates on the
middle output, by $p^t$.

In a linear factor the conjugated discrepancy is the exponential
of the exact Lie algebra element
\[
 r^{w_j}\beta_j
 \operatorname{Ad}(A_E^{-1})\operatorname{Ad}(A_M^{-1})u,
 \qquad u=\operatorname{Ad}(A_P^{-1})\mathcal U_j .
\]
The vector estimate gives $\|u\|=e^{B_j^*m_1+O(L)}$.
In the two frames the last adjoint action is conjugation by
$D_E^{-1}L_E^{-1}$. After the bounded-log distortion of
conjugation by $L_E^{-1}$, the diagonal conjugation has unique
largest rate at entry $(d,1)$. The row $p^t$ extracting this
entry from the inverse adjoint action in the input frame has
norm $e^{B_j^*m_3+O(L)}$, by the inverse distortion bound.
The operator after removing this row has norm at most
$e^{(B_j^*-g_j)m_3+O(L)}$ for some $g_j>0$, by the next
largest rate. Since $\exp(z E_{d1})=I+z E_{d1}$ translates
only the last flag coordinate, the smoothness of the exponential
and the chart estimate apply directly.

Thus in either type of factor the leading change, restricted
to $x_j$, is the scalar
\begin{equation}\label{inverse:change}
 z_j=r^{w_j}\beta_j\,p^t\mathcal R_j(A_{M,j}^{-1})u ,
 \qquad |z_j|\le R^{w_j}\beta_j e^{O(L)} .
\end{equation}
The remaining error in all coordinates is bounded by
\[
 R^{w_j}\beta_j e^{C L}
 \bigl(e^{-g_jm_3}+\mathbf1_{\{j\ {\rm affine}\}}e^{-a_1m_1}\bigr),
\]
where the second term is omitted in a linear factor. All constants
in this bound and in \eqref{inverse:change} are fixed independently
of $N,t$ and the block multiples. Choose $C_0$ to absorb the
leading upper bound at mesh $s$. After fixing $N$, choose
$K_1,K_3$ so the error is $o(\varepsilon^{w_j})$ for every
$j$, using the positive gaps and $a_1>0$. The leading change
in inactive factors is also $o(\varepsilon^{w_j})$ once $t'$
is large. These bounds continue to hold for any fixed sufficiently
large $K_2$ by using the stated absolute deviations. Finally
$T_0$ can make $R$ smaller than $e^{-C L}$ for any fixed
required $C$, uniformly~in~$r$.

\subsection*{Both acceptance bounds}
Expose $P,E,V',X',U'^\infty$ for the analysis of a wrong
candidate. All lists are now fixed independently of $M$.
On the preceding bounds any witnessing cell has coarse labels
within boundedly many neighbors of the true coarse label and
fine $Q_D$ labels within boundedly many neighbors of the true
fine quotient label. This follows from \eqref{inverse:change}
on the coarse scale and the error bound in every other fine
coordinate. Since every cell in the list at $b'$ projects to
$b'$, only those neighboring lists can contribute, even though
the test searches all lists. Thus at most
$C e^{\alpha_D(N+C_0)L}$ possible cells need be considered.
Each confines the vector of
$z_j/R^{w_j}$ for $j\in D$ to a box of sides $O(e^{-Nw_jL})$.

Normalize $p,u$ to unit vectors in \eqref{inverse:change}.
Because $c w_j=B_j^*$ the multiplier in Lemma~\ref{inverse:box}
is then
\[
 b_j=\beta_j e^{-B_j^*(m_1+m_3)}\|p\|\|u\|.
\]
Its bounds in that lemma follow from \eqref{inverse:stage}
with a fixed $C_*$. We use the lemma on the unrestricted middle
law. Any exceptions depending on $M$ in the geometric estimates
have already been charged in probability, and no conditioning
on those estimates is necessary. The probability of acceptance
is bounded by exponentially small terms plus
\[
 C\exp\!\left\{
 [-(W_D-\alpha_D)N+\alpha_D C_0+C_1(t+1)]L\right\}.
\]
Choose $N$ sufficiently large after $t$ and then $K_1,K_3,K_2$
as above, including the lower bound of Lemma~\ref{inverse:box}.
This gives exponentially small acceptance. Conversely if all
$\beta_j^{1/w_j}\le e^{-A_0L}$ for sufficiently large $A_0$,
all changes are $o(\varepsilon^{w_j})$ by the same upper bounds.
The true retained cell then witnesses acceptance except on
the discarded events, giving a positive uniform lower bound.

Start with $t_0=3$ and take $k$ successive stages. At stage
$i=0,\ldots,k-1$ make the choices just described with $t=t_i$
for every nonempty $D$, then choose $t_{i+1}$ sufficiently
large for $t'$ in all of them. For a discrepancy in the second
range of the proposition at least one normalized size
$\beta_j^{1/w_j}$ is above $e^{-3L}$ for large $L$. Some interval
$(e^{-t_{i+1}L},e^{-t_i L})$ therefore contains none of these
$k$ sizes. Taking the indices at least $e^{-t_iL}$ as $D$
gives \eqref{inverse:stage}. Take all observations independently
given $g$ and intersect the tests. One test gives the small
upper bound, and conditional independence gives the positive
lower bound in the first range. Choose $T_0,A_0$ for the finite
family and reduce $\delta$ if necessary.
\end{proof}

\section{Recovering the entropy of exact products}\label{inverse:recovery}

Fix the length $n$ and put $G=G_n$, $L=L_0\log(n+2)$, where
$L_0$ will be sufficiently large. We work conditionally on
$U^n$. We first compare a coarse product label to the stationary
observation and then account for all further refinements.

\subsection{A coarse label}

Use homogeneous matrices for affine maps. For two products
define
\[
 \Delta(g,h)=\max_j\max\{\|g_j^{-1}h_j-I\|_\infty,
                    \|h_j^{-1}g_j-I\|_\infty\}^{1/w_j},
\]
with entrywise maximum norms. At radius $\delta_n=e^{-T_0L}$
take a maximal separated subset of the finite product set and
assign each product to a center at distance at most $\delta_n$,
assigning each center to itself. Call the label $Q$ and the
center $c_Q$. In a class use the chart
$z_j(g)=c_{Q,j}^{-1}g_j-I$ with distance
\[
 d(g,h)=\max_j\|z_j(g)-z_j(h)\|_\infty^{1/w_j}.
\]
By left normalization, equivalence of norms and the local
logarithm there are fixed $C_-,C_+\ge1$ with
\[
 C_-^{-1} d(g,h)\le d_0(g,h)\le C_+d(g,h)
\]
in every such class of sufficiently small radius. Choose
$C_p\ge\max(C_-,2C_+)$ in Proposition~\ref{inverse:testsprop}
before fixing $T_0$. This allows the factor of two for rounding
the cell sides and applies at radius $\delta_n$ for all large $n$.

Let $(X',U'^\infty)$ be a fresh stationary input and
$X_{\rm out}=G X'$. We claim
\begin{equation}\label{inverse:coarse}
 H(Q\mid X_{\rm out})=o(n),\qquad
 H(Q\mid U^n)=nb+o(n).
\end{equation}
For the first estimate choose an orthogonal frame $O$ adapted
to each output flag. In that factor put
$\Lambda_n=\operatorname{diag}(e^{n\lambda_i})$. With probability
tending to one,
\[
 M=\Lambda_n^{-1}O^t A_G,\qquad
 \|M\|+\|M^{-1}\|\le e^{o(n)} .
\]
Indeed row $i$ before rescaling is orthogonal on the output
side to the images of the first $i-1$ input flag axes. Their
volume is $e^{n\sum_{p<i}\lambda_p+o(n)}$ in probability by
independent input transversality and the exterior norm estimates.
Adjoining an arbitrary unit input vector and using the top
$i$-volume bound controls that row by the ratio of these
volumes. The determinant gives the inverse bound. In affine
factors also subtract the observed output point before applying
$\Lambda_n^{-1}O^t$. The resulting translation is $-M Y'$,
again of subexponential size by tightness of the input.

Use deterministic sublinear errors with probability tending to
one in these estimates. The centers of the corresponding classes
have the same bounds with slightly larger sublinear errors,
since they differ by small right multipliers. At fixed output
the normalized centers so obtained have pairwise Euclidean
separation at least $e^{-o(n)}$. Indeed the same left normalizations
cancel in each relative product, the inverses have subexponential
norm and $\delta_n^{\max_j w_j}=e^{-o(n)}$. Packing in the
fixed-dimensional coefficient space gives a list of at most
$e^{o(n)}$ centers. The complement has vanishing probability and
costs at most $n\log|\mathcal A|$ on that event. This proves
the first estimate. The second has upper bound $nb+o(n)$ by
\eqref{inverse:word} for the joint output given the entire
concatenated mark stream, since the fresh marks are independent
of the prefix.

For the lower bound write
\[
 H(Q\mid U^n)=I(W^n;Q,X',U'^\infty\mid U^n).
\]
Expand by the letter chain rule. At position $i$, knowing the
preceding prefix, undo it on $c_Q X'$. The resulting observation
converges in probability to the true suffix output, uniformly
over $i\le n$. In fact the suffix acts on $G^{-1}c_Q X'$ in
place of $X'$. The relative multiplier differs from identity
by $O(\delta_n)$ and is independent of $X'$. For points use
tightness of $Y'$ and uniform tightness of the suffix operator
norm over all lengths by negative top drift. In an exterior
representation the input unit wedge changes by $O(\delta_n)$
up to normalization and sign. Its component along the top right
singular line of the true suffix has modulus at least
$\sqrt{\delta_n}$ except with probability $O(\delta_n^{\alpha/2})$.
After the suffix action the projective error is therefore
$O(\sqrt{\delta_n})$ on this event.

For any fixed finite continuity partition $\mathcal P$ of the
stationary output space this reproduces the true label with
uniformly vanishing error, since each true suffix has the same
stationary law. Denote the true and reproduced labels at position
$i$ by $\Pi_i$ and $\widehat\Pi_i$. The finite-alphabet error bound
gives $H(\Pi_i\mid\widehat\Pi_i)=o_{\mathcal P}(1)$ uniformly in
$i$. With $\mathcal M_i=(W^{i-1},U^n,U'^\infty)$ each chain term satisfies
\[
 \begin{aligned}
 &I(W_i;Q,X',U'^\infty\mid W^{i-1},U^n)\\
 &\qquad=I(W_i;Q,X'\mid\mathcal M_i)\\
 &\qquad\ge I(W_i;\Pi_i\mid\mathcal M_i)-H(\Pi_i\mid\widehat\Pi_i)\\
 &\qquad=I(W_1;\mathcal P(X)\mid U^\infty)-o_{\mathcal P}(1).
 \end{aligned}
\]
Indeed the fresh marks are independent of the prefix,
$\widehat\Pi_i$ is computed from $Q,X'$ and the preceding letters,
and the true suffix is independent of the preceding pairs.
Sum and then increase
finite continuity partitions to generate the Borel field
(using a countable basis of balls with null boundaries).
Martingale convergence for the finite letter proves
\eqref{inverse:coarse}.

\subsection{Information available to the tests}

Let $\mathcal O$ denote the combined observations of
Proposition~\ref{inverse:testsprop} for $G$. For one observation
$\mathcal O_i$ the output alone has the joint law of
$X_{\rm out}$ with $Q,U^n$ by stationarity. Thus
$I(Q;\mathcal O_i\mid U^n)\ge nb-o(n)$.
On the other hand
\[
 I(G;\mathcal O_i\mid U^n)\le nb+O(L).
\]
Indeed, first supply all marks after the prefix, including those
of the fresh word. The concatenated output with these marks has
information at most $nb$ by \eqref{inverse:word}. Revealing
the fresh word costs $O(L)$, and the independent frame costs
nothing. These data include all the required observations.
As $Q$ is a function of $G$, subtraction gives
$I(G;\mathcal O_i\mid Q,U^n)=o(n)$. Conditional independence
of the observations given $G,U^n$ and the chain rule imply
\begin{equation}\label{inverse:budget}
 I(G;\mathcal O\mid Q,U^n)
 \le\sum_i I(G;\mathcal O_i\mid Q,U^n)=o(n).
\end{equation}
In particular no new observation can be charged separately at
each scale in the argument below.

\subsection{Charging entropy at a refinement}

\begin{lemma}\label{inverse:charge}
In any probability space let $I_0$ label at most $e^{D L}$
children, and let $J$ be a finite refinement. For every good
value $j$ of $J$ suppose some test of $\mathcal O$ accepts
with probability at least $p_0>0$ given $J=j$, and with
probability at most $e^{-\delta L}$ given any child different
from $I_0(j)$. For all sufficiently large $L$,
\[
 H(I_0)\le C\bigl(I(J;\mathcal O)+L\mathbb P(J\text{ bad})
                          +L e^{-2L}\bigr),
\]
where $C$ depends only on $p_0,\delta,D$.
\end{lemma}

\begin{proof}
Let $P_j$ and $P$ be the law of the observation given $J=j$
and its mixed law. Write $p_i$ for occupied child masses and
$x_i=-\log p_i$. The mixed acceptance for the test of good $j$
in child $i$ is at most $p_i+e^{-\delta L}$. By relative entropy
on the binary outcome,
\[
 D_{\rm KL}(P_j\Vert P)\ge p_0\min(x_i,\delta L)-2\log 2.
\]
This controls $x_i$ up to a constant factor when it exceeds a
sufficiently large fixed threshold and is at most $(D+2)L$.
The total contribution above $(D+2)L$ is $O(L e^{-2L})$ by
the child count and monotonicity of $x e^{-x}$ there. Bad
refined values below that cutoff cost at most
$(D+2)L\mathbb P(J\text{ bad})$.

For bounded $x_i$ use $x_i\le C(1-p_i)$. For an independent
copy $J'$ and a good $j$ in child $i$, the squared total
variation distance between $P_j$ and $P_{J'}$ has expectation
at least $(1-p_i)(p_0-e^{-\delta L})^2$ by applying the test
and Jensen's inequality on each other child. Averaged over
$J$ the same distance has expectation at most
$C I(J;\mathcal O)$ by the triangle inequality through $P$
and Pinsker's inequality. These estimates give the claim
without any fixed additive cost per refinement.
\end{proof}

\subsection{How many scales can contribute?}

Only polynomially many dyadic intervals $[2^a,2^{a+1})$ contain
a positive within-class distance $d$, across all classes together.
Choose a pair per occupied interval and group these pairs by
a maximizing factor and the residue of $a$ modulo three. In one
group the corresponding positive absolute entry values in
$c_{Q,j}^{-1}(g_j-h_j)$ increase by a factor of at least four,
since $w_j\ge1$. Each value is, up to sign, an evaluation of
an integer polynomial in the fixed collection of letter and
inverse matrix entries. The centers are actual products.
Expansion gives degrees $O(n)$, sums of absolute coefficients
bounded by $e^{O(n)}$, and at most $M=n^{O(1)}$ monomials in
the common list. If the group has $q$ selected values, geometric
growth makes all their subset sums distinct. Counting formal
coefficient lists gives
\[
 2^q\le(1+2q e^{O(n)})^M .
\]
Since the number of pairs is at most exponential, taking logs
gives $q=n^{O(1)}$. This argument needs no bound on the smallest
positive distance.

\subsection{Summing with one family of observations}

At fixed $Q$ use nested dyadic grids $D_i$ in the chart $z$ at
radii $r_i=\delta_n e^{-iL}$ for $i\ge0$. Round the side
$r_i^{w_j}$ up to a dyadic length in block $j$. Use a common
random translation uniform modulo the coarsest grid, independent
of the data. All entropies below are for fixed translations
and then averaged. The first grid costs $O(1)$ given $Q$,
and each parent has at most $e^{D L}$ next children for a fixed
$D$ determined by the dimensions and weights.

Call level $i$ active if any positive within-class distance lies
in $[r_i e^{-2L},2r_i]$. Each occupied dyadic interval can meet
only boundedly many of these ranges. At an active level apply
Lemma~\ref{inverse:charge} conditionally on $(Q,U^n,D_i)$ with
$I_0=D_{i+1}$ and $J=D_{i+s}$ for a fixed integer $s>A_0+3$.
Choose an actual representative in each occupied refined cell.
Call it good if every coordinate in every block $j$ is farther
than $(r_i e^{-2L})^{w_j}$ from the corresponding next grid
boundaries. The whole refined cell is then in the near range
of the test at radius $r_i$ for its representative, whereas
every different next child is in the far range. This uses the
chart comparison with $d_0$, the parent bound $2r_i$, and
the slack in $s$. For a sample in a bad cell some boundary
is within twice the indicated width. Uniform translation
modulo each next grid therefore gives average bad probability
$O(e^{-L})$. After averaging over the conditioning, the step
entropy is bounded up to a constant by
\[
 I(D_{i+s};\mathcal O\mid Q,U^n,D_i)+O(L e^{-L})
\]
in translation average. For any fixed grids the sum over active
levels of the information terms is at most
$s I(G;\mathcal O\mid Q,U^n)$, by expanding the increments of
the nested labels. This uses the very same $\mathcal O$ at
every level.

At any other level let $d_i$ be the largest positive within-class
distance below $r_i e^{-2L}$, or zero if absent. Every occupied
parent has diameter at most $d_i$. If a parent splits, each
sample in that parent is within $d_i^{w_j}$ of a next boundary
in some coordinate of some block $j$. The average step entropy
is therefore at most
\[
 C L\sum_j (d_i/r_{i+1})^{w_j}.
\]
Group these levels by the occupied dyadic interval of $d_i>0$.
Within each group the inverse radii grow at least geometrically
and $d_i$ varies by at most a factor two. The largest ratio
is below $e^{-L}$, so each group costs $O(L e^{-L})$.

The grids eventually distinguish the finite product set in each
class. All error terms together are $O(n^{O(1)}L e^{-L})=o(1)$
on choosing $L_0$ sufficiently large. We deduce by
\eqref{inverse:budget} that
\[
 H(G\mid Q,U^n)\le O(1)+O(I(G;\mathcal O\mid Q,U^n))+o(1)=o(n).
\]
Together with \eqref{inverse:coarse} this proves $h=b$ whenever
all deletions have strict deficits.

\subsection{Conclusion}

\begin{proof}[Proof of Theorem~\ref{inverse:main}]
For finite marks we have proved the inverse implication at each
cut by contraposition. The product and capacity bounds imply
$b_A\le h_B+K_A-K_B$ for every $B\le A$. Starting at $A$, while
the product bound is strict, decrease a state saving the entire
capacity difference. This finite process reaches a cut with
$b_B=h_B$, at latest the empty cut, and summation proves
\eqref{inverse:minimum}.

For standard Borel marks take increasing finite generating
partitions of the mark space. The conditional informations
converge to the desired ones by martingale convergence for the
finite first letter, applied with and without $X_B$. At each
fixed length the analogous convergence holds for the conditional
product entropy. Its normalized infimum over lengths commutes
with the infimum over partition stages, so the rates converge
as well. All capacity bounds and the finite minimum formula
pass to the limit. If $b_A<h_A$ a minimizing cut $B$ is strictly
below $A$ in some coordinate. Along any path down to $B$ all
single-step capacity bounds must be equalities, since their sum
and $b_B\le h_B$ give equality in \eqref{inverse:minimum}.
This proves the claim also for these marks.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{inverse:line}]
The flag has one coordinate of rate $2\chi$.
Lemma~\ref{inverse:scalar-lemma} for the empty preceding list
and constant marks gives dimension $b/(2\chi)$ in the chart at
almost every independent frame. For a fixed such frame the
coordinate map is a smooth local diffeomorphism on a full-measure
open set. Theorem~\ref{inverse:main} gives $b=\min(h,2\chi)$.
Reversal of the word and inversion preserve each product entropy,
and inversion preserves the singular gap in dimension two.
The inverse law is again Zariski dense.
\end{proof}

\section*{Use of AI}
The proofs in this paper were developed mainly by GPT~6.3 Astra, with Gemini Neon.
Claude (Anthropic) wrote or revised this text. GPT 6.3 Astra and Claude wrote the Lean formalization.
The author directed the work through custom agentic tooling and has little to no
understanding of the details of the proofs. The paper has been checked by
independent AI referees but has not undergone human review.
Lean checks the proof of the theorems as they are stated in Lean, but it does
not check that those statements are equivalent to the results in this paper.
The Lean code is at \url{https://github.com/shok-ing/maths-2026/tree/main/lean/product-entropy}.

\end{document}